\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\G}{\mathcal G}
\title{Tight union-closed families and odd counterexamples\\to Frankl's conjecture}
\author{Christopher D. Long}
\date{23 December 2026}
\hypersetup{pdftitle={Tight union-closed families and odd counterexamples to Frankl's conjecture},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We answer the equivalence question of van der Hout and Roos by applying
the equality theorem for Frankl's conjecture. We also prove the equivalence of the two unique-abundance conjectures of Poonen in the formulations of Kabela, Polák and Teska. We give a quantitative
reduction. From any separating union-closed family of $m$ sets on $n$
used points with all frequencies at most one half, other than a power set,
we obtain a separating counterexample of odd size on
$O(nm\log^2 m)$ points. We arrange fibres in randomly oriented
two-by-two squares. A bound on the number of distinct traces of unions
gives this bound. A compact description of the output can be constructed
deterministically in quasipolynomial time.
\end{abstract}

\section{The equivalence question}
We consider finite union-closed families $\F$ of distinct finite sets with
nonempty union $V$. Let $p_i$ be the fraction of rows containing $i\in V$.
A family is \emph{tight} if all $p_i\le 1/2$ and \emph{clean} if the
ground is $V$ and the incidence columns are distinct (the separating
condition). We count the empty
set if present. Frankl's conjecture asserts that some $p_i\ge 1/2$.

\begin{corollary}\label{equiv}
The following universal assertions about clean tight families containing
the empty set are each equivalent to Frankl's conjecture.
\begin{enumerate}
\item The family is $2^V$.
\item The family is closed under complementation in $V$.
\item All frequencies equal $1/2$.
\item The number of rows is even.
\end{enumerate}
\end{corollary}

\begin{proof}
These are Conjectures 6.1--6.4 of van der Hout and Roos
\cite[pp.~16--17]{vr}. They proved the forward chain and the equivalence
of the fourth assertion with Frankl's conjecture. They asked after
Proposition 6.2 whether the first three are also equivalent to it.
Under Frankl's conjecture, the equality theorem \cite[Theorem~1]{eq}
makes every separating family other than a power set have maximum
frequency strictly above half. This gives the first assertion.
\end{proof}

The corollary is a direct application of the earlier theorem. The next four sections give an independent proof with a bound on the larger ground
needed in the reverse construction. In particular, we do not assume
Frankl's conjecture in that construction.

\section{A finite bound}
For integers $m\ge2$ put
\begin{equation}\label{params}
 R=2^{16}\lceil\log_2 m\rceil,\quad q=7(Rm+1),\quad
 T=2q,\quad a=512\lceil\log_2 T\rceil,\quad B(m)=aT .
\end{equation}
Thus $B(m)=O(m\log^2 m)$. We use the estimates
$T>10^6$ and $T/m\ge30000\ln T$. Indeed, with $r=\lceil\log_2 m\rceil$
we have $T<2^{20}r2^r$ and $\ln T<16r$.

\begin{theorem}\label{odd}
Suppose a clean tight family on $n$ points has $m$ rows and is not a
power set. There is a clean union-closed family containing the empty set
with an odd number of rows, all frequencies strictly below half, at most
$nB(m)$ points and at most $m^{B(m)}+1$ rows.
\end{theorem}

We prove a statement that also applies to families with abundant points.
All probabilities and covariances for a given family use a uniform row.

\begin{lemma}\label{drop}
Suppose a family of $m$ rows has either a point of frequency in $(0,1/2)$
or two points of frequency $1/2$ with negative covariance.
On $B(m)$ disjoint copies of its ground there is a union-closed family
in which every copy of each point $i$ has frequency at most
$(1-1/T)p_i$.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{odd} from Lemma~\ref{drop}]
If either hypothesis holds, apply the lemma. Otherwise all frequencies
are half and all pair covariances are nonnegative. For each $i$ the
subfamily omitting $i$ is tight, since for $j\ne i$ its frequency is
$1-2\Pr(i,j\text{ both present})\le 1/2$. Every such $j$ still occurs by
cleanness and equality of the original degrees. If some covariance is
positive, one such subfamily has a deficient point, so apply the lemma
there.

In the remaining case all distinct pairs are independent. Every subfamily
omitting one point is clean on the other points. Indeed, two columns
agreeing throughout that subfamily must disagree on every row containing
the omitted point, since their disagreement probability is $1/2$.
They agree on the top row. The subfamily cannot be a power set since
doubling its size would give $2^n$ original rows. Recurse on it, with
half as many rows. A tight family on one used point is a power set,
so the procedure must reach the lemma.

For an input of $m'$ rows the lemma's construction below gives at most
$(T+1)M$ rows, where $M\le(m')^{a(T-14)}$ and the parameters are
evaluated at $m'$. This is at most $(m')^{B(m')}\le m^{B(m)}$.
Adjoin the empty set if necessary. If the count is even, remove a minimal
nonempty row. This preserves closure, and strictness persists since each
degree before removal is at most half the even count minus one.
A strict counterexample containing the empty set has at least three
nonempty rows. Finally identify equal columns and discard unused points.
These operations preserve all surviving frequencies and distinguish all
rows.
\end{proof}

\section{The array of fibres}

Use the one or two points of Lemma~\ref{drop} as a trace. A symbol $y$
denotes the family of rows with trace $y$. The additional symbol $E$
denotes the family consisting only of the empty set, with zero trace.
Each symbol represents a nonempty union-closed family. In the two-point
case write the probabilities of $00,01,10,11$ as $v,w,w,v$. Then
$0<v<1/4<w$, since the top row contains both points. In the one-point
case write $p$ for the frequency.

Build a $T$ by $T$ array, grouped into $q$ pairs of rows and $q$ pairs
of columns. Index pairs by residues modulo $q$. The type of each square
depends only on column index minus row index. Use seven residues for
constant $E$ squares. For the others use the following rules.
\begin{itemize}
\item For one point, take $N=(T-14)p$ residues for squares alternating
$0,1$ and the rest for constant zero squares.
\item For two points, take $h=(T-14)v$ residues for squares alternating
$00,11$ and the rest for squares alternating $01,10$. If $h\ge3q/7$,
include among the former all residues congruent to $0,1,3$ modulo seven,
choosing the seven $E$ residues outside them.
\end{itemize}
All counts are integers by \eqref{params}. In every alternating square
choose independently and uniformly which symbol occupies the main
diagonal, placing the other on the opposite diagonal.
Each row and column now has 14 entries $E$ and otherwise the original
trace proportions exactly. For a set of array rows take the bitwise
union of their traces in each column.

\begin{lemma}\label{array}
Set $k=\lceil8\log_2 T\rceil$. Some choice of orientations has all the
following applicable properties.
\begin{enumerate}
\item For one point any two distinct rows have union with at least
$N+N/4$ ones.
\item For two points the union of any two or more distinct rows has
at most $W-T/32$ disagreements, where $W=(T-14)2w$ counts the entries
$01$ and $10$ in one row.
\item Put $z=q-N$ for one point and $z=7$ for two. In any union
of at least $k$ rows, each bit is zero in at most $2(2z+k)$ columns.
\end{enumerate}
\end{lemma}
\begin{proof}
For one point, rows in the same pair contribute $N$ extra ones.
For different pairs, each of the second row's $N$ alternating squares
contributes an extra one with probability at least half, independently
over column pairs. The probability of fewer than $N/4$ extra ones is at
most $\exp(-N/8)$ by Hoeffding's inequality \cite{hoeffding}.

For two points consider first two rows from different pairs.
In a column outside their $E$ squares the disagreement probability
of their union is $1/2$ unless both squares alternate $00,11$, when it
is zero. If $h\ge3q/7$, at least $q/7$ column pairs have both squares
of this last type, since differences of $0,1,3$ cover all residues
modulo seven. The expected disagreement fraction is at most $3/7+14/q$,
whereas $W/T\ge1/2-7/q$. If $h<3q/7$ the expectation is at most
$1/2+14/q$ and $W/T=(q-7-h)/q>4/7-7/q$.

For three rows from distinct pairs count instead the columns missing
at least one bit. The expected fraction is at most $2(1/2)^3+21/q$.
This count bounds disagreements in every further union.
Two rows in the same pair already cover both bits outside their seven
$E$ squares. In each random test the mean is below $W/T$ by at least
$1/16$. Averaging the $q$ independent fractions in $[0,1]$ from the
column pairs, the probability of exceeding $W/T-1/32$ is at most
$\exp(-q/512)$ by the same inequality.

Finally put $L=2z+k$. If a bit is absent in more than $2L$ columns
of a union of at least $k$ rows, select $k$ rows and $L$ such columns
in distinct column pairs. Each selected row meets at least $L-z\ge L/2$
alternating squares there. Two rows in one pair cannot both miss the bit
in an alternating square. Otherwise the relevant orientations are
independent. Thus the probability of any such witness, for either bit,
is at most
\[
 2T^{k+L}2^{-kL/2}\le 2T^{-2L}.
\]
If $L>q$ there is no witness. Adding the preceding failure bounds over
at most $T^2$ pairs and $T^3$ triples gives a sum below one by
\eqref{params}, using $N\ge(T-14)/m$ in the one-point case.
\end{proof}

\section{Counting distinct traces}

\begin{proof}[Proof of Lemma~\ref{drop}]
Fix an array as in Lemma~\ref{array}. For each row form the Cartesian
product of its $T$ families and take the $a$-fold Cartesian power of this
product. Call the resulting families $P_j$, all of the same size $M$.
Their traces are distinct by the first two parts of the lemma, so they
are disjoint. In their union each copy of $i$ has frequency
$(1-14/T)p_i$ by column balance.

Let $\HH$ be the union closure of all $P_j$. Each $P_j$ is itself
union-closed, so an additional row is a union taken from two or more
distinct indices. The union trace $y=(y_1,\ldots,y_T)$ is repeated in each of the $a$
copies. Mark the positions where all selected entries are $E$. At every
unmarked position the union belongs to the original fibre of the given
trace, by union closure. At marked positions it is forced empty.
There are at most 14 such positions, so the number of markings per trace is at most $T^{15}$.
At a marked position there is just one choice, at most the size of
the zero fibre. Write $D$ for the log of $M^{1/a}$ minus the log of
the product of the $T$ original fibre sizes for $y$. The size bound
per marked trace is $M\exp(-aD)$.

For one point put $u=|\{j:y_j=1\}|$ and
$\lambda=\ln((1-p)/p)$. Direct comparison gives
\begin{equation}\label{loss}
 D=(u-N)\lambda-14\ln(m(1-p))\ge (u-N)\lambda/2 .
\end{equation}
Indeed $u-N\ge N/4$ and $p\lambda\ge 1/(2m)$, using
$\lambda\ge2(1-2p)$ for $p\ge1/4$ and $\lambda\ge\ln3$ otherwise.
Thus $N\lambda/8\ge14\ln m$.

First suppose $p<1/4$. Here $u-N\ge u/5$ and
$\lambda\ge \frac13\ln(e/p)$, so $D\ge (u/30)\ln(e/p)$.
Since $u\ge 5N/4\ge Tp$, there are at most
$\binom Tu\le(e/p)^u$ traces of weight $u$. The total number of extra
rows divided by $M$ is at most
\[
 T^{15}\sum_{u\ge 5N/4}^{T}(e/p)^{-(a/30-1)u}<T^{-2}.
\]

For $p\ge1/4$ set $\delta=1-2p\ge1/m$. Then \eqref{loss} gives
$D\ge N\lambda/8\ge T\delta/32$.
For two points set $\delta=1/m$. If the union trace has $b$
disagreements, then
\[
 D=(W-b)\ln(w/v)-14\ln(mv)\ge T\delta/64,
\]
since $W-b\ge T/32$ and $\ln(w/v)\ge(w-v)/w\ge 1/m$
by integrality of the fibre sizes.

In these last two cases we count union traces using the final part of
Lemma~\ref{array}. The unions of fewer than $k$ rows give at most
$T^{k+1}$ traces. For the rest, each bit is specified by its at most
$2L$ zero positions, where $L=2z+k$. Thus even with markings the count
is at most
\[
 T^{15}\big(T^{k+1}+T^{4L+2}\big)\le T^{6T\delta}.
\]
Here $z\le 7+T\delta/2$, $k\le12\ln T$ and $T\delta\ge30000\ln T$.
The fraction of $M$ contributed by additional rows is at most
$T^{6T\delta}\exp(-aT\delta/64)<T^{-2}$.

Consequently $|\HH|\le(T+1)M$ and each copied frequency is positive and at most
$(1-14/T)p_i+T^{-3}\le(1-1/T)p_i$, since $p_i\ge1/m$.
\end{proof}

\newpage
\section{Finding the array}

\begin{corollary}\label{algorithm}
Given the incidence matrix in Theorem~\ref{odd}, one can construct
in $\exp(O(\log^2 m))$ bit operations a description of polynomial
length in $m$ of a clean odd counterexample, using products, union
closure, projection and deletion of one specified row.
\end{corollary}
\begin{proof}
All rounded logarithms in the construction are computable by integer
bit lengths, using $\lceil\log_2(T^8)\rceil$ for $k$.
First construct an array by conditional expectations. Count the failed
pair and triple tests in the proof of Lemma~\ref{array}. Also count,
for each bit, the $k$-row subsets whose union misses that bit in more
than $2L$ columns. The expected sum is below one. Indeed each bad subset
for a bit contributes at least one witness to the last union bound in
that proof. Checking subsets of exactly $k$ rows suffices by monotonicity.

Fix any subset under test. Conditional on any previously fixed square
orientations, the counts from distinct column pairs remain independent.
Within one column pair enumerate at most $2^k$ assignments of the
relevant free orientations to obtain a distribution on $\{0,1,2\}$.
Convolution over the $q$ column pairs gives the exact conditional
probability of failure. The dyadic denominators divide $2^{q^2}$.
There are $T^{O(k)}$ tests. At each of at most $q^2$ steps choose the
orientation giving the smaller conditional expected sum, breaking ties
arbitrarily. The final integer sum must be zero. This takes
$T^{O(k)}=\exp(O(\log^2 m))$ bit operations.

We need no count of the expanded union closure. Identify equal
columns in $\HH$ by testing them on the generators $\bigcup_j P_j$,
since agreement persists under unions. Within one product, two columns
in the same coordinate can be tested on the corresponding factor.
For different coordinates equality requires both to be constant with
the same value. Detect unused points in the same way. This takes
polynomial time since the original clean family has $n\le m$ by the
argument below. Adjoin the empty set to obtain a clean strict family
$\G$.

To force odd size, take its product with the power set of one fresh
point and remove the singleton consisting of that point. This is a
minimal nonempty row. If $s=|\G|$, the result has $2s-1$ rows, the new
point has degree $s-1$ and each old degree doubles to at most $s-1$.
The rows without the new point preserve cleanness. The description uses
one extra point compared with the bound of Theorem~\ref{odd}.

Finally, for each original point the union of the rows omitting it,
using the empty set for an empty union, determines its entire omission
column by containment. These unions are all distinct and exclude the top,
so there are at most $m$ of them even if the empty set must be added.
\end{proof}

\newpage
\section{A unique point above half}

We use the formulations of Poonen's conjectures in
Kabela, Polák and Teska \cite[Conjectures 2 and 3]{kpt}. Here the
empty set is absent and the frequency inequality is strict.

\begin{corollary}\label{star}
The following statements, each quantified over all finite union-closed
families of nonempty finite sets with precisely one point $x$ of
frequency strictly greater than $1/2$, are equivalent.
\begin{enumerate}
\item Every member contains $x$.
\item If the family is separating, its members are exactly the subsets
of the used ground containing $x$.
\end{enumerate}
\end{corollary}
\begin{proof}
The second implies the first by \cite[Proposition 7]{kpt}. Indeed, one
may identify equal incidence columns. The point $x$ has no twin, and
neither the number of sets nor any surviving frequency changes.

Conversely, assume the first assertion. By \cite[Proposition 7]{kpt}
it implies their Conjecture 4 and hence Frankl's conjecture. In a
separating instance erase $x$ from every member. Since $x$ is
universal, the resulting rows are distinct. The remaining columns are
still distinct and their frequencies are at most half. If there are no
remaining points the family is $\{\varnothing\}$. Otherwise the
equality theorem \cite[Theorem~1]{eq} makes it a power set.
Restoring $x$ gives the second assertion.
\end{proof}

The argument uses Frankl's conjecture on all finite grounds. It does
not establish the reverse of the bounded-ground implication of \cite[Proposition 10]{kpt}
at a prescribed ground size. Neither uniqueness assertion is proved
unconditionally.

Frankl's conjecture remains open.

\paragraph{Provenance.}
The fibre construction is based on \cite{eq}. Christopher D. Long
directed the research. OpenAI ChatGPT and Codex assisted with the
mathematics, verification and writing. The text is primarily AI-generated.

\end{document}